\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\ord}{ord}

\allowdisplaybreaks[1]
\title[Error correction for sparse marginal tables]{Optimal error correction for sparse marginal tables over abelian groups}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Optimal error correction for sparse marginal tables over abelian groups},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We compute the minimum weighted Hamming distance of marginal tables of arrays with at most $s$ atoms over every abelian group, for arbitrary finite alphabets and observed coordinate sets. A decoder allowing cancellations gives sharp sparse multilinear interpolation on Boolean balls over every field. Only covering numbers up to order $1+\lfloor\log_2 s\rfloor$ enter. A recursive decoder corrects every pattern of errors and erasures within the distance bound using polynomially many operations in the total table length. We determine optimal fractional designs for fixed observation widths and apply the decoder to recovery of a Selmer character on a product Galois group from central orders over intermediate fields.
\end{abstract}
\maketitle

\section{The distance formula}

Let $\Omega=\prod_{i=1}^n A_i$ with $2\le |A_i|<\infty$. A table on $I\subseteq[n]$ reports the array
\[
 x_I(a)=\sum_{v\in\Omega:\ v_I=a}x(v),\qquad a\in\prod_{i\in I} A_i .
\]
In particular $x_\varnothing$ is total mass. We observe a finite list $\mathcal I$ of tables, allowing repetitions. Each cell in table $I$ has cost $w_I>0$, which can differ between occurrences. The distance is the sum of costs of unequal cells. The unknown array is nonnegative and has at most $s\ge1$ nonzero entries. There is no restriction on their locations.

Set
\[
 d=\min\{n,1+\lfloor\log_2 s\rfloor\},\qquad
 W(J)=\sum_{I\in\mathcal I:\ I\supseteq J} w_I.
\]

\begin{theorem}\label{dist}
The minimum distance between observations of distinct arrays is
\begin{equation}\label{eq}
 \delta_s=\min_{0\le |J|\le d}2^{|J|}W(J).
\end{equation}
For fixed positive total mass omit $J=\varnothing$ in the minimum. For rational cell values the same conclusions hold, taking the fixed mass rational when prescribed. For integral nonnegative arrays of unrestricted mass the distance is unchanged.
\end{theorem}

\begin{theorem}\label{decoder}
Suppose corrupt reported cells have total cost $E$ and erased cells have total cost $R$. If $2E+R<\delta_s$, one can recover the array exactly with polynomially many arithmetic operations and comparisons in the number of reported cells, counting erasures. This applies also to fixed positive mass with the improved distance of Theorem~\ref{dist}. Locations of erasures alone are required. With unit costs the error and erasure threshold is best possible.
\end{theorem}

The error model is cellwise. One large table may be damaged in many entries and still provide a useful measurement. The cost of a discrepancy on its first nonzero marginal is amplified by a factor exponential in the marginal order. This is related to minimum volumes of trades in design theory \cite{Hw}. The decoder combines an error-and-erasure calculation for product parity constraints, related to concatenated decoding \cite{F}, with a sparse extraction step. Statistical population recovery from random erasures is studied in \cite{MS}. Here we give worst-case guarantees for reported sums.

\begin{proof}[Proof of Theorem~\ref{dist}]
Write $h=x-y$ and take $J$ of minimum size $j$ such that $h_J\ne0$. If $j>0$, every line parallel to a coordinate axis of $h_J$ sums to zero. Such a nonzero array contains at least $2^{j-1}$ entries of each sign. For one coordinate the claim follows from zero sum. With more coordinates, at least two slices perpendicular to the last axis are nonzero, and each has the corresponding zero-line-sum property in the other axes. Induction proves the claim. Hence both $x$ and $y$ require at least $2^{j-1}$ atoms and $j\le d$. Each table containing $J$ has at least $2^j$ unequal entries because summation to $J$ cannot increase support. For $j=0$ it has at least one. This proves the lower bound.

Choose any $J$ in the minimum with $j>0$. Take two symbols in each selected coordinate, fix all others, and separate the resulting binary cube by parity. Put equal positive weights on the even vertices for $x$ and on the odd vertices for $y$. A table missing any coordinate of $J$ sees identical counts. Every other table has exactly $2^j$ disagreements. Rescale for prescribed mass, or use unit weights for integral counts. For $j=0$ compare the empty array with one atom.
\end{proof}

For unit costs, erase as many of the disagreements of a closest pair as permitted, then divide the rest as evenly as possible between the two reports. Thus no decoder can guarantee uniqueness for budgets with $2E+R\ge\delta_s$.

\section{A decoder at the distance bound}

We explain first how to recover all marginals of orders at most $d$. Process the coordinate sets $J$ by increasing size. If total mass is supplied, initialise with it. For each occurrence of $I\supseteq J$ sum the received table down to $J$, erasing a cell if any summand was erased. Each induced array now purports to give the same marginal. Its entries retain the original cell cost. The sum of twice the wrong-cell cost and the erasure cost over these copies is less than $2^{|J|}W(J)$. Indeed every original cell participates in just one sum in its copy, and an erasure can hide further errors.

\begin{lemma}\label{rec}
Suppose a $j$-way array $A$ has all its proper marginals known. Let weighted copies of $A$ of total copy weight $W$ have twice the error cost plus erasure cost strictly below $2^j W$. Then the array can be reconstructed in time polynomial in the length of the copies.
\end{lemma}
\begin{proof}
For $j=0$ use weighted majority of the unerased reports. For $j>0$, slice perpendicular to the last coordinate. Every slice has known proper marginals from the marginals that retain this coordinate. All but at most one slice have defect strictly below $2^{j-1}W$, where defect means twice the error cost plus erasure cost. Run the lower-dimensional procedure once for each slice. It can return a failure or any value when the promise fails.

For each possible exceptional slice keep all other outputs, skipping the choice if one of those failed. Fill the omitted slice by subtracting the others from the known sum of slices. Check the proper marginals and verify the strict defect bound against all copies. A choice omitting the exceptional slice, or any slice when there is none, succeeds by induction. Distinct arrays with the same proper marginals differ in at least $2^j$ cells by the sign argument. Their copies are therefore at distance at least $2^j W$. At a differing cell the two defects sum to at least twice its cost, including when erased. Hence at most one candidate passes.

At any recursion depth the slices are disjoint. There is no recursion on the different choices of exceptional slice, only a check of each choice after the recursive calls have returned. With all alphabet sizes at least two, even direct scans of the copies and all proper marginal tables for every choice take polynomial time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{decoder}]
Apply Lemma~\ref{rec} as above. To extract an atom from any nonempty residual array, one can isolate some atom by fixing at most $\lfloor\log_2 s\rfloor$ coordinates. Indeed, as long as at least two distinct atoms remain, pick a coordinate separating two of them and retain the smallest nonempty fibre by number of atoms. Each step at least halves the number. We need no access to these counts. Search the recovered cells of positive mass with at most $d-1$ fixed coordinates. A cell isolates one atom exactly when every one-coordinate extension of it concentrates its mass in a single symbol. Nonnegativity proves this test and gives the atom and its mass. If $d=n$ one can read the full table instead. Subtract the atom from every marginal and repeat until total mass vanishes.

For complexity let $M$ count all input cells. Positive distance implies every nonempty $J$ under consideration lies in some input table. For each $I$ the total size of all its marginal tables is
$\prod_{i\in I}(1+|A_i|)\le(\prod_{i\in I}|A_i|)^2$.
Thus at most $1+M^2$ cells need be stored before extraction. If $d<n$ then $s<2^d\le M$, and if $d=n$ the full table has size at most $M$. This proves the claim.
\end{proof}

\section{Signed arrays and arbitrary coefficient groups}

Cancellation invalidates the test for an isolated atom. It can even make every one-coordinate extension of a nonempty fibre vanish. The following decoder works without an order, division, or scalar multiplication.

\begin{theorem}\label{groups}
Let the entries belong to any nontrivial abelian group, with equality and addition and subtraction as primitive operations. For support at most $s$ and unrestricted sum, the minimum distance is \eqref{eq}. The complete error and erasure guarantee of Theorem~\ref{decoder} holds with polynomially many operations in the input length. With a prescribed sum the same algorithm works with the term for $J=\varnothing$ deleted.
\end{theorem}
\begin{proof}
Nonzero arrays with vanishing line sums have support at least $2^j$ in $j$ dimensions. The slice induction above uses just two nonempty slices at each step. The difference of two candidate arrays has support at most $2s$, so its first nonzero marginal has order at most $d$. The parity construction works with any common nonzero coefficient, including in characteristic two. This proves the distance assertion. The aggregation and recursive reconstruction of marginal tables use only group operations and equality, with a weighted majority at the leaves.

It remains to invert the recovered low-order tables. For $n$ coordinates and known tables through order $l<n$, use a support budget $s<2^l$. Uniqueness follows because any difference with all these tables zero would require $2^{l+1}$ atoms. When $l=n$ simply read the full table. For budget zero check the zero array. In every call return failure if the proposed answer exceeds the budget or disagrees with any available table.

Delete the last coordinate by summation and recursively recover the resulting array on $n-1$ coordinates with the same budget and order $l$. Next, for each symbol of the last coordinate use the tables containing it to recover its slice on $n-1$ coordinates with order $l-1$ and budget $\lfloor s/2\rfloor$. All but at most one slice obey this budget. Try each possible omitted slice and determine it by subtracting the others from the previously recovered sum. Keep any verified candidate. In particular, a large slice that mimics a small array in all the lower tables causes no difficulty. The correct omission succeeds and uniqueness proves the recursion.

For the operation count, at a fixed depth each call is determined by the coordinates already sliced and the symbols chosen there. The other processed coordinates have been summed away. Hence the number of calls at any depth is bounded by
\[
 \sum_{|J|\le d}\prod_{j\in J}|A_j|\le 1+M^2
\]
by the coverage argument, where $M$ is the input length. Each call uses polynomial work on lists of size at most $s$ and the available tables. A failed candidate can be discarded before expanding it further. If $d=n$ no recursion is necessary. This proves the bound also for estimates with entries in a group of vectors or functions.
\end{proof}

\begin{corollary}\label{interpolate}
Over every field, a multilinear polynomial in $n$ variables with fewer than $2^l$ terms, $1\le l<n$, can be reconstructed from its values on the Boolean points at Hamming distance at most $l$ from the all-ones point. The operation count is polynomial in the number of these points. Both the sparsity threshold and the radius are optimal for uniform recovery at the stated maximum sparsity.
\end{corollary}
\begin{proof}
Index monomials by their binary support vectors. Setting the variables of $J$ to zero and all others to one gives the all-zero cell on $J$. Inclusion and exclusion gives every cell from these evaluations. With $L=\sum_{j\le l}\binom nj$, there are at most $2^l L\le L^2$ cells. Apply the second part of the proof of Theorem~\ref{groups}. Conversely $\prod_{i=1}^{l+1}(1-x_i)$ vanishes on the whole sample. Separating the terms by parity gives indistinguishable inputs of size $2^l$ each, also in characteristic two. Repeat with $l$ factors for radius $l-1$.
\end{proof}

The evaluation set here is fixed and confined to a Boolean ball. Classical sparse interpolation \cite{BT} permits choosing the evaluation points. The same decoding procedure also handles vector coefficients sharing a common sparse support, with componentwise operations.

\section{Optimal coverage}

Assume fixed mass. Tables of width $h$ have a prescribed total weight $B_h$ to be allocated fractionally among all $h$-sets. The optimal distance equals
\begin{equation}\label{design}
 \min_{1\le j\le d}\ 2^j\sum_{h\ge j}B_h
            \frac{\binom hj}{\binom nj}.
\end{equation}
Indeed for fixed $j$ the mean of $W(J)$ over $j$-sets equals the sum in \eqref{design}, by counting contained sets. Uniform allocation at each width attains all the means simultaneously. The same proof allows unrestricted mass by including $j=0$. Thus a budget with linear costs by width leads to a linear programme in at most $n+1$ variables, even though the possible observations number $2^n$.

For a single width $h\ge d$, the fixed-mass optimum is
\[
 B_h\min\left\{\frac{2h}{n},\,2^d\frac{\binom hd}{\binom nd}\right\}.
\]
The successive ratios $2(h-j)/(n-j)$ decrease, so the minimum is at an endpoint. A uniform block design of strength $d$ attains the bound with unit costs whenever such a design exists. For example, on eight coordinates with $s=3$, use the fourteen affine planes in $\mathbb F_2^3$ as four-coordinate tables. Each point occurs seven times and each pair three times. The resulting distance is $\min(14,12)=12$, and any five arbitrary cell errors can be corrected.

\section{Central orders on product covers}

Let $H/F$ be finite Galois with group $\Delta=\prod_{i=1}^n G_i$, each $G_i$ nontrivial. Take a semisimple geometric representation $D$ of the absolute Galois group of $F$ of weight $-1$, over a finite extension of $\Q_\ell$ splitting the factors. Here geometric means unramified outside finitely many places and de Rham above $\ell$. Use a fixed complex embedding for Euler factors and geometric Frobenius. Write the character of the Bloch--Kato finite Selmer space $H^1_f(H,D|_H)$ as
\[
 \sum_\tau m_\tau\chi_\tau,\qquad
 \tau=\boxtimes_i\tau_i,\qquad \tau_i\in\operatorname{Irr}(G_i).
\]
For $I\subseteq[n]$ let $\Delta_I=\prod_{i\in I}G_i$ and $F_I=H^{\Delta_I}$. The observations are individual central orders
\[
 b_I(\rho)=\ord_{z=0}
 L_{\rm fin}\big(D|_{F_I}\otimes\rho^\vee,z\big),
 \qquad \rho\in\operatorname{Irr}(\Delta_I),
\]
inflating $\rho$ along $H/F_I$. Thus a narrow table uses only a few group factors in the twist and moves the base field.

\begin{corollary}\label{result:4}
If at most $s$ distinct types occur, the tables of central orders recover all $m_\tau$ with the error and erasure guarantee of Theorem~\ref{decoder}. When the dimension over $H$ is known the fixed-mass improvement applies for positive dimension. The distance is sharp for the underlying restriction problem on all finite-dimensional representations of $\Delta$ of unrestricted dimension.
\end{corollary}
\begin{proof}
The Selmer character formula \cite[Corollary~1.2]{OXII} over $F_I$ identifies $b_I(\rho)$ with the multiplicity of $\rho$ in the restriction of this same Selmer module to $\Delta_I$. Hence
\[
 (\dim\rho)b_I(\rho)=\sum_{\tau:\ \tau_I=\rho}(\dim\tau)m_\tau .
\]
This is the required marginal of $x(\tau)=(\dim\tau)m_\tau$. Scaling each cell by its known dimension preserves errors and erasures. For sharpness on representations, multiply both parity arrays in the distance proof by a common multiple of all type dimensions and divide pointwise by those dimensions to obtain genuine multiplicities.
\end{proof}

In a multiquadratic extension every cell is a quadratic or trivial twist and the dimension weights disappear. With eight quadratic factors and at most three active characters the affine-plane design above uses $14\cdot16$ scalar orders to correct five cell errors. The arithmetic theorem supplies the marginal identity. The distance and reconstruction depend only on the product alphabets.

\section*{Stability at the least marginal order}
Take the binary cube, $n\ge 2d$, and one copy of every table of
order at most $d=1+\lfloor\log_2 s\rfloor$. For signed data the first
nonzero marginal used in Theorem~\ref{groups} can be arbitrarily
small. One would like a quantitative substitute that also survives
erasure of cells. Compare the partial identification problem of
Wigderson and Yehudayoff (\emph{Population recovery and partial
identification}) and the random erasures in \cite{MS}.

\begin{slateconjecture}
There is an absolute $C$ such that every real array $h$ with
$0<|\operatorname{supp}h|\le 2s$ and total sum zero satisfies
\[
 \#\{(I,a): |I|\le d,\ |h_I(a)|\ge (2s)^{-C}\|h\|_1\}
 \ \ge\ 2^d .
\]
Thus the full distance of the parity example in
Theorem~\ref{dist} would persist at polynomial resolution.
\end{slateconjecture}

\begin{slatequestion}
Over $\mathbb F_2$ let the reported cells be flipped independently
with fixed probability $p\in(0,1/2)$. For $s=2^d-1$ and $d\to\infty$,
what is the sharp threshold for vanishing minimax probability of
incorrect recovery of an array of support at most $s$, as a function
of $2^d/\log\binom nd$? A point mass and its sum modulo two with the
indicator of any coordinate $d$-cube through that point give competing
inputs whose discrepancies occupy different tables.
\end{slatequestion}

\begin{slatequestion}
In Corollary~\ref{interpolate}, restrict to rational coefficients,
at most $2^{d-1}$ monomials and queries of radius at most $d$.
What is the worst-case deterministic adaptive query complexity
when $2\le d=o(\log n)$? Can it be bounded by
$2^{O(d)}\binom n{d-1}$? The obstruction to a fixed list comes from splitting the
expansion of $\prod_{i\in J}(1-x_i)$ into halves for each zero
set $J$ of size $d$.
\end{slatequestion}

\end{document}